\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,tabularx,array,xurl,needspace}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Amber}{HTML}{926018}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\hypersetup{pdftitle={Convolution factors and fractional powers on algebraic hypersurfaces}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}

\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Law}{Law}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Convolution factors and fractional powers on algebraic hypersurfaces}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
Let a nonpoint probability law be supported on the zero set of a real
polynomial of degree $k$ whose leading homogeneous part is nonzero in every
nonzero real direction. If the law has affine dimension $r$, every
factorization into nonpoint probability laws has at most $r(k-1)$ factors.
Its entire Laplace transform has a complex zero of multiplicity at most
$k-1$, and all its local probability powers lie in $q^{-1}\N$ for one
integer $q\le k-1$. More precisely, the complete set of admissible powers
is $q^{-1}(S\setminus\{0\})$ for a numerical semigroup $S$ containing $q$.
Both bounds are attained simultaneously by laws with full affine span on
smooth compact algebraic hypersurfaces.

The factor bound follows by polarizing the polynomial on a sum of
two-point sets and applying Tverberg's theorem to the factor displacements.
The zero bound follows by taking an Esscher limit at the least imaginary
distance of a complex zero. The leading Taylor term there is a power of
the real normal, whose order is smaller than the elliptic differential
operator. Every local probability power of a compactly supported law is
automatically compactly supported, so the zero obstruction applies
without a global moment-generating-function assumption on the power.

For laws on a sphere we determine every convolution divisor. There is a
unique decomposition into indecomposable laws on pairwise orthogonal
subspaces, and, modulo translation, the divisors are exactly the products
of subsets of these factors. Their divisor order is a finite Boolean
lattice. There are at most $r$ factors, with equality exactly for products
of two-point laws on orthogonal axes. The proof includes a short cumulant
argument for the compact case of independent-subspace identifiability.
\end{abstract}
\maketitle

\section{Introduction}

A support constraint can limit how many independent random vectors
contribute to a sum. It can also restrict the real exponents for which a
probability law admits a convolution power. These questions involve
different factorizations: the summands in the first question may have
arbitrary distributions, whereas the second question fixes one Laplace
transform and raises it to a real power. We give sharp bounds for both
questions from a single algebraic condition on the support.

Write a real polynomial of degree $k$ as
\[
 p(x)=p_k(x)+p_{k-1}(x)+\cdots+p_0(x),
\]
where $p_j$ is homogeneous of degree $j$. Our assumption is
\begin{equation}\label{eq:ellipticity}
 p_k(v)\ne0\qquad(v\in\R^d\setminus\{0\}).
\end{equation}
Thus the constant-coefficient operator $p(D)$ is elliptic. This assumption
also makes the real zero set $Z(p)=\{x:p(x)=0\}$ compact: the leading term
has absolute value at least $c|x|^k$, whereas the lower terms are
$O(|x|^{k-1})$. If $d\ge2$, condition~\eqref{eq:ellipticity} forces $k$
to be even. No regularity or irreducibility of $Z(p)$ is assumed.

For a probability law $\mu$ on $\R^d$, put
\[
 E_\mu=\spanop(\supp\mu-\supp\mu),\qquad
 r=\dim E_\mu.
\]
The number $r$ is its affine dimension. A law is \emph{nonpoint} if
$r\ge1$. A convolution factor is always a probability law, and a
factorization counts only nonpoint factors.

\begin{maintheorem}[Sharp number of convolution factors]\label{thm:factors}
Suppose $\mu$ is a nonpoint probability law supported on $Z(p)$, where
$p$ has degree $k$ and satisfies~\eqref{eq:ellipticity}. If
\begin{equation}\label{eq:factorization}
 \mu=\mu_1*\cdots*\mu_n
\end{equation}
and every $\mu_i$ is nonpoint, then
\begin{equation}\label{eq:factorbound}
 n\le r(k-1).
\end{equation}
Consequently $\mu$ has a finite factorization into convolution
indecomposable laws. Any convergent series of independent random vectors
with law $\mu$ has at most $r(k-1)$ nonconstant terms.
\end{maintheorem}

Here \emph{convolution indecomposable} means that every factorization
into two probability laws has a point-mass factor. The series assertion
concerns series that converge in probability; any deterministic centering
of their partial sums is also allowed.

Let $\mu$ be compactly supported and write
\begin{equation}\label{eq:laplace}
 h(z)=\int e^{z\cdot x}\mu(dx),\qquad z\in\C^d,
 \qquad
 \Lambda_{\mathrm{loc}}(\mu)
 =\{t>0:h^t=M_\rho\text{ near }0\text{ for a probability law }\rho\}.
\end{equation}
The power near zero uses the analytic logarithm with $\log h(0)=0$.
The usual J\o rgensen set $\Lambda(\mu)$ \cite{Jorgensen} requires equality throughout
the real natural domain. A \emph{numerical semigroup} is an additive
submonoid of $\N_0=\{0,1,2,\ldots\}$ with finite complement.

\begin{maintheorem}[Complex zeros and all local powers]\label{thm:powers}
Under the assumptions of Theorem~\ref{thm:factors}, the entire function
$h$ has a complex zero of multiplicity at most $k-1$. There is a unique
integer $q\ge1$ and a unique numerical semigroup $S$ containing $q$ such that
\begin{equation}\label{eq:numericalsemigroup}
 \Lambda_{\mathrm{loc}}(\mu)=\Lambda(\mu)
 =\frac1q\bigl(S\setminus\{0\}\bigr),
 \qquad q\le k-1.
\end{equation}
Every admissible power is a unique compactly supported probability law
$\rho_t$, with
\begin{equation}\label{eq:convexsupport}
 \conv\supp\rho_t=t\,\conv\supp\mu.
\end{equation}
In particular, every admissible exponent is rational with reduced
denominator at most $k-1$, and every identical integer convolution root
has order at most $k-1$. For $k=2$, both sets of powers are exactly $\N$.
\end{maintheorem}

Multiplicity means the degree of the first nonzero homogeneous Taylor
term. The proof gives a little more information: after a real Esscher
tilt, a restriction to a complex line in a real direction has a zero of
order at most $k-1$. That single one-variable zero bounds all admissible
exponents. The numerical semigroup in~\eqref{eq:numericalsemigroup} may
omit $1$, so the law with transform $h^{1/q}$ need not exist. A classical
example of Dugu\'e exhibits this distinction in Section~\ref{sec:sharp}.

The quadratic case also permits a complete description of the factors
in~\eqref{eq:factorization}. Translate $\mu$ to have mean zero and work in
$E_\mu$. Orthogonal projections below refer to its Euclidean inner product.

\begin{maintheorem}[Every convolution divisor of a sphere law]
\label{thm:sphere}
Let $\mu$ be a nonpoint probability law supported on a Euclidean sphere,
with affine dimension $r$. After centering, there is a unique unordered
orthogonal decomposition
\begin{equation}\label{eq:canonical}
 E_\mu=E_1\oplus\cdots\oplus E_s,\qquad
 \mu=\nu_1*\cdots*\nu_s,
\end{equation}
where each $\nu_i$ is nonpoint, has affine span $E_i$, is supported on a
sphere in $E_i$, and is convolution indecomposable. Each factor is the law
of the orthogonal projection of $\mu$ onto $E_i$.

Every centered convolution divisor is exactly
\begin{equation}\label{eq:booleandivisors}
 \nu_J=\mathop{*}_{i\in J}\nu_i,
 \qquad J\subseteq\{1,\ldots,s\},\qquad \nu_\varnothing=\delta_0.
\end{equation}
Moreover, $\nu_J$ divides $\nu_L$ if and only if $J\subseteq L$.
Thus there are exactly $2^s$ divisors modulo translation.
We have $s\le r$, with equality if and only if $\mu$ is a product of
nonpoint two-point laws on mutually orthogonal axes.
\end{maintheorem}

An arbitrary factorization is therefore obtained by partitioning the
canonical factors into groups and allocating translations whose sum is
the mean. For an ellipsoid, the same conclusion holds with orthogonality
in the inner product defined by its positive definite quadratic form.

\begin{maintheorem}[Simultaneous sharpness on smooth hypersurfaces]
\label{thm:sharp}
For every $d\ge1$ and every even $k\ge2$, there is a degree-$k$ real
polynomial satisfying~\eqref{eq:ellipticity} whose zero set is a smooth
compact hypersurface, and a probability law $\mu$ with full affine span
supported on that hypersurface, such that
\[
 \mu\text{ has }d(k-1)\text{ nonpoint convolution factors},
 \qquad
 \Lambda_{\mathrm{loc}}(\mu)=\frac1{k-1}\N.
\]
All zeros of its entire Laplace transform have multiplicity at least
$k-1$, and some have multiplicity exactly $k-1$.
For $d=1$, the same conclusions hold for every $k\ge2$.
\end{maintheorem}

\begin{table}[t]
\centering\small
\caption{What the support equation determines. In the first two rows,
$p_k$ is nonzero in every nonzero real direction.}
\begin{tabularx}{\textwidth}{@{}p{.23\textwidth}Xp{.20\textwidth}@{}}
\toprule
Object & Conclusion & Statement \\
\midrule
Arbitrary probability factors
 & At most $r(k-1)$ nonpoint factors, including nonidentical factors
 & Theorem~\ref{thm:factors} \\
Real convolution powers
 & A discrete numerical semigroup with denominator $q\le k-1$
 & Theorem~\ref{thm:powers} \\
Sphere-supported laws
 & Unique orthogonal indecomposable factors; all divisors form a Boolean lattice
 & Theorem~\ref{thm:sphere} \\
Smooth compact examples
 & Factor count, denominator and zero multiplicity attain their bounds together
 & Theorem~\ref{thm:sharp} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection*{Relation to earlier work}
The arithmetic of probability laws, including nonunique factorizations
and powers with missing smaller roots, is classical; see Dugu\'e
\cite{Dugue}. Albeverio, Gottschalk and Wu \cite{AGW1998,AGW2000}
study additive sets of admissible convolution powers and restrictions
arising from topology and zeros of characteristic functions. We use the
local Laplace formulation, for which compact support allows passage to
an entire transform and gives an exact integer multiplicity obstruction.
The additional conclusion here is that an elliptic support equation of
degree $k$ supplies a zero of order at most $k-1$, uniformly over the law.

The factor bound has a direct connection to geometric Littlewood--Offord
theory. Fox, Kwan and Spink \cite[Theorem~1.3 and Section~1.3]{FKS}
relate concentration on a set to the exclusion of sums of two-point sets.
Their Lemma~6.1 excludes $d+1$ such summands for any set in convex
position; their discussion also gives qualitative finite-sum exclusion
for algebraic sets containing no line segment. Grebennikov and Kwan
\cite[Theorems~1.6--1.8]{GK} obtain sharp orders of concentration for
sets in convex position and semialgebraic sets containing no line segment.
Our finite-sum statement
identifies the exact uniform threshold $d(k-1)+1$ under
\eqref{eq:ellipticity}. Its proof uses Tverberg's theorem
\cite{Tverberg1966,Tverberg1981} and the leading polarization of $p$.
The bound is attained even when the real hypersurface is smooth and compact.

Uniqueness of irreducible independent-subspace decompositions is the
subject of Gutch and Theis \cite{GT}. Section~\ref{sec:sphere} proves
the compact orthogonal case directly from cumulants. The support equation
of a sphere then turns every convolution factorization into such an
orthogonal decomposition, which yields the complete divisor description.

The sphere zero theorem and its application to quadratic total variance
were established in \cite{ErcanQTV}, following the convex-order programme
\cite{ErcanVB}. Theorem~\ref{thm:powers} extends its analytic argument
from the second-order sphere equation to arbitrary elliptic polynomial
support equations. The present proofs include the compactness of local
powers, the zero argument, the factor bound and the divisor classification.

\section{Polynomial constraints on sums}\label{sec:sumsets}

We first separate the polynomial identity from the probabilistic
factorization. Let $T$ denote the symmetric $k$-linear polarization of
$p_k$, normalized by
\[
 T(v,\ldots,v)=p_k(v).
\]

\begin{lemma}[Mixed differences]\label{lem:polarization}
Let $A_1,\ldots,A_n\subseteq\R^d$ be nonempty sets and suppose
$p=0$ on $A_1+\cdots+A_n$. For $k$ distinct indices
$i_1,\ldots,i_k$ and vectors
$u_j\in\spanop(A_{i_j}-A_{i_j})$,
\begin{equation}\label{eq:mixedpolarization}
 T(u_1,\ldots,u_k)=0.
\end{equation}
In particular, for any real polynomial of degree $k$, a sum contained
in its zero set has at most $k-1$ summands whose affine spans are all
$\R^d$.
\end{lemma}

\begin{proof}
Initially take $u_j=b_{i_j}-a_{i_j}$ with
$a_{i_j},b_{i_j}\in A_{i_j}$, and fix one point in each remaining set.
The $k$ successive finite differences of $p$ in these directions vanish,
because all $2^k$ evaluation points belong to $A_1+\cdots+A_n$.
For a degree-$k$ polynomial, that mixed difference is the constant
$k!T(u_1,\ldots,u_k)$. Multilinearity extends the identity to the stated
spans. If $k$ summands all have full affine span, the identity holds for
arbitrary $u_1,\ldots,u_k\in\R^d$, contradicting $p_k\ne0$.
\end{proof}

\begin{lemma}[A linear consequence of Tverberg's theorem]
\label{lem:tverberg}
Let $v_1,\ldots,v_n$ be nonzero vectors spanning a real space of dimension
$r$. If $n\ge r(k-1)+1$, there are $k$ pairwise disjoint nonempty index
sets $I_1,\ldots,I_k$ and a nonzero vector
\begin{equation}\label{eq:commonspan}
 w\in\bigcap_{j=1}^k\spanop\{v_i:i\in I_j\}.
\end{equation}
\end{lemma}

\begin{proof}
Choose a linear functional $\ell$ which is nonzero at every $v_i$ and
put $u_i=v_i/\ell(v_i)$. These points lie in the affine hyperplane
$\ell=1$, of dimension $r-1$. Tverberg's theorem partitions
$r(k-1)+1$ of them into $k$ nonempty sets with a common point $w$ in
their convex hulls. The theorem applies to indexed points with repetitions
by a perturbation and compactness argument. Since $\ell(w)=1$, the point
$w$ is nonzero; replacing $u_i$ by its scalar multiple $v_i$ gives
\eqref{eq:commonspan}.
\end{proof}

\begin{proposition}[Sharp exclusion of sums of two-point sets]
\label{prop:cubes}
If $p$ satisfies~\eqref{eq:ellipticity} and
\begin{equation}\label{eq:cube}
 a+\left\{\sum_{i=1}^n\varepsilon_i v_i:
             \varepsilon_i\in\{0,1\}\right\}\subseteq Z(p),
 \qquad v_i\ne0,
\end{equation}
then
\[
 n\le(k-1)\dim\spanop\{v_1,\ldots,v_n\}.
\]
\end{proposition}

\begin{proof}
Assume the opposite and use Lemma~\ref{lem:tverberg} to obtain $I_j,w$.
Write $w=\sum_{i\in I_j}c_{j,i}v_i$ for each $j$. Lemma
\ref{lem:polarization} gives $T(v_{i_1},\ldots,v_{i_k})=0$ whenever
the indices are distinct. On expanding $T(w,\ldots,w)$ using the
$k$ disjoint index sets, every term is of this form. Hence
\[
 p_k(w)=T(w,\ldots,w)=0,
\]
contradicting~\eqref{eq:ellipticity} and $w\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factors}]
The support of a convolution contains the sum of its factor supports.
Choose two distinct points $a_i,b_i\in\supp\mu_i$ and put
$v_i=b_i-a_i$. Their sums form~\eqref{eq:cube} inside $\supp\mu$.
Every $v_i$ belongs to $E_\mu$, since fixing points from the other factors
exhibits $v_i$ as a difference of two points of $\supp\mu$.
Proposition~\ref{prop:cubes} proves~\eqref{eq:factorbound}.

Every factor of a compactly supported probability law is compactly
supported: fix a point in the support of the complementary factor, and
translate its sum with the first support into $\supp\mu$. Repeatedly
split any decomposable nonpoint factor. Each split increases the number
of nonpoint factors by one, so~\eqref{eq:factorbound} makes this process
stop after finitely many steps. Its terminal factors are indecomposable.

For a series of independent vectors converging in probability, isolate
any finite set of terms. Subtracting those terms from the convergent
partial sums gives a limit independent of them. The law of the series
therefore has these term laws as simultaneous convolution factors.
Choosing more than $r(k-1)$ nonconstant terms contradicts the bound.
The same argument absorbs any deterministic centering into the
complementary law.
\end{proof}

\begin{corollary}[Convolution roots under a polynomial constraint]
\label{cor:fullspanroots}
If a probability law with full affine span is supported on the zero set
of any nonzero polynomial of degree $k$, every identical convolution
root has order at most $k-1$. This assertion does not require
\eqref{eq:ellipticity} or a moment assumption.
\end{corollary}

\begin{proof}
If $\mu=\rho^{*n}$, then
$\spanop(\supp\rho-\supp\rho)=E_\mu=\R^d$.
Apply the last assertion of Lemma~\ref{lem:polarization} to the $n$
copies of $\supp\rho$.
\end{proof}

\section{Local powers of compactly supported laws}\label{sec:local}

The next lemma concerns every compactly supported law. It gives the
global analytic object needed to use complex zeros.

\begin{lemma}[Automatic compactness of a local probability power]
\label{lem:compactpower}
Let $\mu$ be compactly supported, let $t>0$, and suppose a probability
law $\rho$ has moment-generating function $M_\rho=h^t$ on a neighborhood
of zero. Then $M_\rho$ is finite everywhere on $\R^d$,
$M_\rho=h^t$ there, and~\eqref{eq:convexsupport} holds.
In particular $\rho$ is compactly supported and its Laplace transform
is entire. The local probability power is unique.
\end{lemma}

\begin{proof}
Fix $u\in\R^d$ and put $F(s)=\E e^{s u\cdot Y}$ for $Y\sim\rho$.
Let $I$ be the interior of its interval of finiteness. It contains zero,
and on $I$ real analyticity gives
\[
 F(s)=h(su)^t.
\]
We prove that $I$ has no finite right endpoint $b$. The function $h(bu)$
is positive. Hence $h(su)^t$ has a holomorphic continuation $g$ to a
complex disk about $b$. On a smaller disk it and its Cauchy derivative
bounds are uniform. Consequently there are $B,R>0$ such that, for every
real $s_0<b$ sufficiently close to $b$ and every $j\ge0$,
\begin{equation}\label{eq:evenmoments}
 0\le\E (u\cdot Y)^{2j}e^{s_0u\cdot Y}
   =g^{(2j)}(s_0)\le B(2j)!R^{-2j}.
\end{equation}
For $0<a<R$, monotone convergence applied to the power series of
$\cosh$ gives
\[
 \E\bigl[e^{s_0u\cdot Y}\cosh(a u\cdot Y)\bigr]
 \le B\sum_{j\ge0}(a/R)^{2j}<\infty.
\]
Both $F(s_0+a)$ and $F(s_0-a)$ are finite. Taking $s_0$ close enough
to $b$ contradicts the definition of $b$. The left endpoint is treated
identically. Thus $F(s)=h(su)^t$ for all real $s$.

Let $K=\conv\supp\mu$, and let $H_K(u)=\sup_{x\in K}u\cdot x$
be its support function. For $s>0$,
\[
 \E e^{s u\cdot Y}=h(su)^t\le e^{stH_K(u)}.
\]
Markov's inequality, followed by $s\to\infty$, shows that
$u\cdot Y\le tH_K(u)$ almost surely. It suffices to impose these
inequalities on a countable dense set of directions, so $Y\in tK$
almost surely. This proves compactness.

For any compactly supported probability law $\eta$,
\[
 \lim_{s\to\infty}\frac1s\log M_\eta(su)
   =H_{\conv\supp\eta}(u).
\]
The upper bound follows from the support, and the lower bound follows
by integrating over any neighborhood of a support point with
$u\cdot x>H_{\conv\supp\eta}(u)-\varepsilon$.
Applying this identity to $\mu$ and $\rho$ proves
\eqref{eq:convexsupport}. Uniqueness is the usual uniqueness of a
moment-generating function on a neighborhood of zero.
\end{proof}

\begin{remark}
For rational exponents, the lemma also covers convolution equations
$\rho^{*b}=\mu^{*a}$ without an initial moment assumption on $\rho$.
The right side is compactly supported, so $\rho$ is compactly supported
by the support argument used above. Positivity of real Laplace transforms
then gives $M_\rho=h^{a/b}$ throughout $\R^d$.
\end{remark}

\section{The degree bounds a complex zero}\label{sec:zeros}

The support equation is equivalent to
\begin{equation}\label{eq:ellipticPDE}
 p(D)h=0.
\end{equation}
Every Esscher tilt has the same support equation. This retention of the
operator permits a limit at the least imaginary distance of a zero.

\begin{lemma}[The first Taylor term at a nearest zero]
\label{lem:normal}
Let $F$ be holomorphic near $ib\in\C^d$, where $b\in\R^d\setminus\{0\}$.
Suppose $F$ is not identically zero, $F(ib)=0$, and $F$ has no zeros with imaginary norm smaller than
$|b|$ near $ib$. If $P$ is its first nonzero homogeneous Taylor term,
of degree $m$, then
\begin{equation}\label{eq:purenormal}
 P(v)=c(b\cdot v)^m\qquad(c\ne0).
\end{equation}
If also $p(D)F=0$ near $ib$ and $p$ satisfies
\eqref{eq:ellipticity}, then $m\le k-1$.
\end{lemma}

\begin{proof}
Suppose $P(v)=0$ but $b\cdot v\ne0$. Multiplying $v$ by a complex
scalar arranges $b\cdot\operatorname{Im}v<0$. Choose $w$ with
$P(w)\ne0$. The polynomial $s\mapsto P(v+sw)$ is nonzero and has a
zero at $s=0$. Choose a small circle $|s|=\eta$ on which it is nonzero,
and small enough that
\[
 b\cdot\operatorname{Im}(v+sw)<0\qquad(|s|\le\eta).
\]
As $\varepsilon\downarrow0$,
\[
 \varepsilon^{-m}F(ib+\varepsilon(v+sw))\longrightarrow P(v+sw)
\]
uniformly on that circle. Rouch\'e's theorem supplies a zero with
$|s_\varepsilon|<\eta$. Its imaginary part has squared norm
\[
 |b|^2+2\varepsilon b\cdot\operatorname{Im}(v+s_\varepsilon w)
       +O(\varepsilon^2)<|b|^2,
\]
which is impossible. Hence $\{P=0\}\subseteq\{b\cdot v=0\}$.

Choose linear complex coordinates with $b\cdot v=v_1$.
The polynomial $P(1,v_2,\ldots,v_d)$ has no zeros and is therefore
constant: every nonconstant complex polynomial has a zero on a suitable
affine complex line. Homogeneity gives~\eqref{eq:purenormal}.

If $m\ge k$, the term of lowest degree in $p(D)F$ is $p_k(D)P$.
By~\eqref{eq:purenormal} it equals
\[
 c\frac{m!}{(m-k)!}\,p_k(b)(b\cdot v)^{m-k},
\]
which is nonzero by~\eqref{eq:ellipticity}. This contradicts
$p(D)F=0$ and proves $m<k$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[Pale] (-4.1,-1.0) rectangle (4.1,1.0);
 \draw[Blue,dashed] (-4.1,1.0)--(4.1,1.0);
 \draw[Blue,dashed] (-4.1,-1.0)--(4.1,-1.0);
 \draw[->,Ink] (-4.3,0)--(4.4,0) node[right] {real direction};
 \draw[->,Ink] (0,-1.4)--(0,2.1) node[above] {imaginary normal};
 \fill[Coral] (0,1.0) circle (2.5pt);
 \node[above right,Coral] at (.1,1.0) {$ib$, a nearest zero};
 \node[Blue,align=center] at (-2.4,.48)
  {zero-free tube\\$|\operatorname{Im}z|<r_*$};
 \draw[->,very thick,Teal] (.1,.93)--(1.15,.35);
 \draw[Teal] (1.15,.35) circle (.17);
 \node[Teal,anchor=west,align=left] at (1.5,.51)
  {a forbidden tangent\\would create a nearer zero};
 \node[Ink,align=center] at (0,-1.87)
  {$P(v)=c(b\cdot v)^m$,\quad $p_k(b)\ne0$\quad$\Longrightarrow$\quad$m<k$.};
\end{tikzpicture}
\caption{The normal complex slice in Lemma~\ref{lem:normal}.
The geometry of the zero-free tube determines the first Taylor term.
The degree of the retained elliptic operator then bounds its multiplicity.}
\label{fig:zero}
\end{figure}

\begin{proposition}[A low-order zero after a real tilt]
\label{prop:lowzero}
Let $\mu$ satisfy the assumptions of Theorem~\ref{thm:powers}.
There are $a,b\in\R^d$, with $b\ne0$, such that
$w\mapsto h(a+wb)$ has a zero of order $m_0$ with
$1\le m_0\le k-1$.
\end{proposition}

\begin{proof}
First $h$ has a complex zero. Choose a real direction $e$ with
$\Var(e\cdot X)>0$. The function $h(se)$ is entire of exponential type.
If it had no zeros, it would have an entire logarithm $g$ with $g(0)=0$
and $\operatorname{Re}g(s)\le C|s|$. The Borel--Carath\'eodory inequality
and the Cauchy estimates on disks of increasing radius imply $g''=0$.
This would force $\Var(e\cdot X)=0$. Hence a complex zero exists.

Choose $R>0$ with $\supp\mu\subseteq\{|x|\le R\}$. For real $a,b$
with $|b|<\pi/(2R)$,
\[
 \operatorname{Re}\frac{h(a+ib)}{h(a)}
 =\int\cos(b\cdot x)\,\mu_a(dx)>0,
 \qquad
 \mu_a(dx)=\frac{e^{a\cdot x}}{h(a)}\mu(dx).
\]
Therefore
\[
 r_*:=\inf\{|\operatorname{Im}z|:h(z)=0\}>0.
\]
Choose zeros $a_j+ib_j$ with $|b_j|\to r_*$. Passing to subsequences,
$b_j\to b$ with $|b|=r_*$ and $\mu_{a_j}\Rightarrow\mu_\infty$.
The tilted laws are all supported on the same compact subset of $Z(p)$,
so their transforms
\[
 h_j(z)=\frac{h(a_j+z)}{h(a_j)}\longrightarrow
 h_\infty(z)=\int e^{z\cdot x}\mu_\infty(dx)
\]
converge locally uniformly with all derivatives on $\C^d$.
We have $h_\infty(0)=1$, $h_\infty(ib)=0$ and
$p(D)h_\infty=0$.

Each $h_j$ is zero-free in the tube $|\operatorname{Im}z|<r_*$.
Its limit is also zero-free there by Hurwitz's theorem. The several-variable
statement follows by applying the one-variable theorem on a small complex
line through any proposed zero; the limit is not identically zero because
$h_\infty(0)=1$.
Lemma~\ref{lem:normal} gives a first Taylor term
$c(b\cdot v)^m$ with $m\le k-1$ at $ib$.

The one-variable function $w\mapsto h_\infty(wb)$ thus has a zero
of order $m$ at $w=i$. Choose a small disk about $i$ containing exactly
these $m$ zeros counted with multiplicity, with no boundary zero.
Rouch\'e's theorem gives the same total count for $h_j(wb)$ when $j$
is large. At least one of its zeros has order $m_0\le m\le k-1$.
Since $h_j(wb)=h(a_j+wb)/h(a_j)$, this is the required slice of $h$.
Its zero has multivariate multiplicity at most $m_0$ as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}]
Proposition~\ref{prop:lowzero} proves the claimed zero bound. Fix its
slice and its zero of order $m_0$. If $t\in\Lambda_{\mathrm{loc}}(\mu)$,
Lemma~\ref{lem:compactpower} makes $M=M_{\rho_t}$ entire and gives
$M=h^t$ on $\R^d$. The identities
\begin{equation}\label{eq:logderivative}
 h\,\partial_jM=tM\,\partial_jh\qquad(1\le j\le d)
\end{equation}
hold on all of $\C^d$ by analytic continuation.

Restrict to the line $a+wb$ in Proposition~\ref{prop:lowzero}. The
restriction of $M$ is not identically zero, because $M(a)>0$.
At a zero of $h$ of order $m_0$, compare the leading terms in the
one-variable version of~\eqref{eq:logderivative}. If $\ell\ge0$ is the
order of $M$ there, the comparison gives
\[
 \ell=t m_0.
\]
Thus $m_0t$ is a positive integer, and
$\Lambda_{\mathrm{loc}}(\mu)\subseteq m_0^{-1}\N$.

For completeness, this lattice inclusion determines the arithmetic form
of the entire set. Put
\[
 A=\{0\}\cup m_0\Lambda_{\mathrm{loc}}(\mu)\subseteq\N_0.
\]
It is an additive submonoid, since products of moment-generating functions
are moment-generating functions. It contains $m_0\N_0$.
Let $g$ be the greatest common divisor of its positive elements and set
$q=m_0/g$, $S=A/g$. Then $q\in S$ and the greatest common divisor of
$S$ is one. The residues of $S$ modulo $q$ form an additive submonoid
of the finite group $\Z/q\Z$, hence a subgroup. Since the greatest common
divisor is one, this subgroup is the whole group. Choose $s_j\in S$ in
each residue class $j$. Every integer in that class at least $s_j$ belongs
to $S$, by adding copies of $q$. Hence $S$ has finite complement.
This proves~\eqref{eq:numericalsemigroup}, with $q\le m_0\le k-1$.

The additive subgroup of $\R$ generated by the admissible exponents is
$q^{-1}\Z$, so $q$ is unique, and then so is $S$.
Lemma~\ref{lem:compactpower} proves equality of the local and global sets,
uniqueness of every power, and~\eqref{eq:convexsupport}.
An identical root of order $n$ corresponds to $1/n\in\Lambda$, so
$q/n\in\N$ and $n\le q\le k-1$. Finally, for $k=2$ we have $q=1$;
since $q\in S$, necessarily $S=\N_0$.
\end{proof}

\section{All factors of a sphere-supported law}\label{sec:sphere}

The geometric restriction on a spherical convolution is especially rigid.

\begin{lemma}[Orthogonality of spherical factors]\label{lem:orthogonal}
If $\mu=\rho*\sigma$ is supported on a sphere, then
\[
 E_\rho\perp E_\sigma.
\]
After centering, $\rho$ and $\sigma$ are the laws of the corresponding
orthogonal projections of $\mu$. Each factor is supported on a sphere
in its own affine span.
\end{lemma}

\begin{proof}
Write the containing sphere as $|x-c|^2=R^2$.
For $x,x'\in\supp\rho$ and $y,y'\in\supp\sigma$, its equation holds
at $x+y,x'+y,x+y',x'+y'$. Taking a mixed difference gives
\[
 2(x-x')\cdot(y-y')=0.
\]
This proves orthogonality of the difference spans. Center the two laws.
Their supports now lie in orthogonal linear spaces, so projecting their
independent sum recovers each summand. Finally, the squared norm to $c$
splits into the two projected squared norms and a constant from the
orthogonal complement. Fixing one support point in the other factor
shows that each projected squared norm is constant.
\end{proof}

We include the identifiability argument used below. It is the compact
orthogonal case of independent-subspace uniqueness \cite{GT}.

\begin{lemma}[Commuting independence projections]\label{lem:commuting}
Let $X$ have a compactly supported law with full affine span in a Euclidean
space $E$. If the two projections $PX,(I-P)X$ are independent and the two
projections $QX,(I-Q)X$ are independent, where $P,Q$ are orthogonal
projections, then $PQ=QP$.
\end{lemma}

\begin{proof}
Let $K(\theta)=\log\E e^{\theta\cdot X}$ and $H(\theta)=D^2K(\theta)$.
An orthogonal projection $P$ gives an independent splitting exactly when
\begin{equation}\label{eq:hessiancommutant}
 PH(\theta)=H(\theta)P\qquad(\theta\in E).
\end{equation}
Indeed independence splits $K$ into functions of $P\theta$ and
$(I-P)\theta$. Conversely the vanishing mixed Hessian in
\eqref{eq:hessiancommutant}, integrated with $K(0)=0$, gives
$K(\theta)=K(P\theta)+K((I-P)\theta)$ and hence independence.

Put $J=PQ-QP$. The operator $J$ is skew-adjoint and commutes with every
$H(\theta)$. Differentiation gives the same commutation for $D_wH$.
Writing $T=D^3K(\theta)$, we obtain
\begin{equation}\label{eq:thirdtensor}
 T(Ju,v,w)=-T(u,Jv,w).
\end{equation}
Symmetry of $T$ and repeated use of~\eqref{eq:thirdtensor} show both
\[
 T(Ju,v,w)=T(u,v,Jw)
 \quad\text{and}\quad
 T(Ju,v,w)=-T(u,v,Jw).
\]
Thus $T(Ju,v,w)=0$ for all $u,v,w,\theta$.
For $a\in\operatorname{ran}J$, the vector $H(\theta)a$ is consequently
constant in $\theta$. If $a\ne0$, full affine span gives
$a^\top H(0)a=\Var(a\cdot X)>0$. Integration along the real line yields
\[
 K(ta)=t\E(a\cdot X)+\frac{t^2}{2}\Var(a\cdot X).
\]
The right side grows quadratically, while compact support gives
$|K(ta)|\le C|t|$. Therefore $\operatorname{ran}J=\{0\}$ and $PQ=QP$.
\end{proof}

\begin{proposition}[Canonical orthogonal independent subspaces]
\label{prop:ISA}
Every centered compactly supported law with full affine span in $E$ has
a unique unordered maximal orthogonal decomposition
$E=E_1\oplus\cdots\oplus E_s$ into independent nonpoint projections.
Every orthogonal independent splitting groups these subspaces.
\end{proposition}

\begin{proof}
Split any component which admits a nontrivial independent orthogonal
splitting. Each split increases the number of nonzero subspaces, so the
procedure stops after at most $\dim E-1$ splits. Let $P_i$ be the terminal
projections. If $Q$ is any other independence projection, Lemma
\ref{lem:commuting} gives $QP_i=P_iQ$. Hence $Q$ restricts to an
orthogonal projection on each $E_i$.
By~\eqref{eq:hessiancommutant}, that restriction gives an independent
splitting of the law on $E_i$. Its terminality makes the restriction
either zero or the identity. Thus $Q$ is the sum of a subset of the $P_i$.
This proves the assertion about every splitting and the uniqueness of
the maximal decomposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Center $\mu$ and work in $E_\mu$. Apply Proposition~\ref{prop:ISA}.
Since the projected components are independent and their sum is
sphere-supported, Lemma~\ref{lem:orthogonal} shows that each component
is sphere-supported in its own subspace.
If any terminal component had a nontrivial convolution factorization,
Lemma~\ref{lem:orthogonal} would turn it into a nontrivial independent
orthogonal splitting. Hence the terminal components are convolution
indecomposable.

For an arbitrary divisor $\rho$ of $\mu$, write $\mu=\rho*\sigma$ and
center the two factors. Lemma~\ref{lem:orthogonal} makes $\rho$ the law
of an orthogonal independent projection. Proposition~\ref{prop:ISA}
then gives exactly~\eqref{eq:booleandivisors}.
Conversely every such subset product is a divisor, with its complement
as complementary factor.

If $\nu_J$ divides $\nu_L$, support differences show
$E_{\nu_J}\subseteq E_{\nu_L}$. These spaces are the orthogonal sums
of the corresponding $E_i$, so $J\subseteq L$. The converse is immediate.
Each $E_i$ is nonzero, giving $s\le r$. Equality means every $E_i$ is
one-dimensional. A nonpoint law on a sphere in a line is a two-point law.
The converse follows directly from independent orthogonal two-point laws.
\end{proof}

\begin{corollary}[A surface component gives indecomposability]
\label{cor:surface}
Let a sphere-supported law have full affine span in $\R^r$, $r\ge2$.
If it assigns positive mass through a nonzero component absolutely
continuous with respect to surface measure on the sphere, then it is
convolution indecomposable.
\end{corollary}

\begin{proof}
A nontrivial decomposition would impose both the sphere equation and
an equation $|P_E(x-c)|^2=R_E^2$, with $0\ne E\ne\R^r$.
The latter function is nonconstant on the sphere: it takes the values
$0$ and $R^2$ on the directions in $E^\perp$ and $E$.
Its fixed level set has zero surface measure, by analyticity in sphere
charts. This contradicts the stated absolutely continuous component.
\end{proof}

\begin{corollary}[Ellipsoids]\label{cor:ellipsoid}
If a nonpoint law is supported on
$\{x:(x-c)^\top A(x-c)=R^2\}$ for a positive definite matrix $A$,
its local probability powers are exactly the positive integers and
its convolution divisors have the description in
Theorem~\ref{thm:sphere}, with $A$-orthogonal subspaces.
\end{corollary}

\begin{proof}
Apply the invertible linear map $x\mapsto A^{1/2}x$.
\end{proof}

\section{Sharp examples and the role of the hypotheses}\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Put $m=k-1$ and let
\begin{equation}\label{eq:gridpolynomial}
 f(t)=\prod_{j=0}^{m}(t-j),\qquad
 p(x)=\sum_{i=1}^d a_i f(x_i),\qquad a_i>0.
\end{equation}
For even $k$, the leading form $\sum_i a_i x_i^k$ is positive in every
nonzero real direction. The zero set is compact and contains the whole
grid $\{0,\ldots,m\}^d$.

We can choose the coefficients so that zero is a regular value.
The critical points of $f$ form a finite set, and none is a zero of $f$
because all its roots are simple. Let $c_*>0$ and $C_*<\infty$ be the
smallest and largest absolute values of these nonzero critical values.
Choose $0<\varepsilon<1$ with
$C_*\varepsilon/(1-\varepsilon)<c_*$, and set $a_i=\varepsilon^{i-1}$.
At a critical point of $p$, every $x_i$ is critical for $f$, and
\[
 |p(x)|\ge |f(x_1)|-\sum_{i=2}^d\varepsilon^{i-1}|f(x_i)|
 \ge c_*-\frac{C_*\varepsilon}{1-\varepsilon}>0.
\]
Thus $\nabla p\ne0$ on $Z(p)$, proving smoothness.

Let $B_{ij}$, $1\le i\le d$, $1\le j\le m$, be independent
Bernoulli variables with probabilities $1/2$, and set
\[
 X=\sum_{i=1}^d\sum_{j=1}^{m}B_{ij}e_i,
 \qquad \mu=\Law(X).
\]
This law has full affine span, is supported on the displayed grid, and
has $dm=d(k-1)$ nonpoint factors. Its transform is
\begin{equation}\label{eq:gridtransform}
 h(z)=\prod_{i=1}^d\left(\frac{1+e^{z_i}}2\right)^m.
\end{equation}
Every zero has multiplicity a positive multiple of $m$, and points on
exactly one of the zero hyperplanes have multiplicity $m$.
If $t>0$ is an admissible local power, Lemma~\ref{lem:compactpower}
and restriction to one coordinate line show that $mt$ must be an integer.
Conversely, for $mt\in\N$, the transform $h^t$ is the transform of
independent binomial coordinates of order $mt$. Hence
$\Lambda_{\mathrm{loc}}(\mu)=m^{-1}\N$.

For $d=1$ and odd $k$, use $p=f$. Its zero set consists of $k$ simple
points, so it is a smooth compact hypersurface in $\R$, and the same
binomial argument applies.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.5cm,y=1.5cm,>=Latex,font=\small]
 \fill[Pale] (0,0) rectangle (3,3);
 \draw[->,Ink] (-.35,-.3)--(3.4,-.3) node[right] {$x$};
 \draw[->,Ink] (-.3,-.35)--(-.3,3.4) node[above] {$y$};
 \foreach \t in {0,1,2,3} {
  \draw[Ink] (\t,-.34)--(\t,-.26);
  \node[below,font=\scriptsize] at (\t,-.34) {$\t$};
  \draw[Ink] (-.34,\t)--(-.26,\t);
  \node[left,font=\scriptsize] at (-.34,\t) {$\t$};
 }
 \draw[Teal,thick] plot coordinates {
  (0.34800,-0.09842)
  (0.29040,-0.09506)
  (0.24000,-0.08913)
  (0.18960,-0.07991)
  (0.14280,-0.06780)
  (0.09960,-0.05296)
  (0.06000,-0.03554)
  (0.02372,-0.01560)
  (-0.01200,0.00882)
  (-0.04271,0.03480)
  (-0.07038,0.06360)
  (-0.09549,0.09600)
  (-0.11640,0.12973)
  (-0.13500,0.16800)
  (-0.14960,0.20760)
  (-0.16110,0.25080)
  (-0.16872,0.29400)
  (-0.17302,0.33720)
  (-0.17444,0.38040)
  (-0.17311,0.42720)
  (-0.16870,0.47760)
  (-0.15194,0.57840)
  (-0.12295,0.69000)
  (-0.08491,0.80160)
  (-0.03720,0.91836)
  (0.01320,1.02774)
  (0.11967,1.24440)
  (0.15624,1.32720)
  (0.17329,1.37400)
  (0.18455,1.41360)
  (0.19207,1.45320)
  (0.19514,1.48920)
  (0.19437,1.52520)
  (0.18916,1.56480)
  (0.17985,1.60440)
  (0.16586,1.64760)
  (0.12307,1.74840)
  (-0.01560,2.03352)
  (-0.06960,2.15891)
  (-0.09840,2.23533)
  (-0.12404,2.31360)
  (-0.14456,2.38920)
  (-0.15905,2.45760)
  (-0.16989,2.53320)
  (-0.17434,2.60520)
  (-0.17223,2.67360)
  (-0.16404,2.73480)
  (-0.14960,2.79240)
  (-0.12857,2.84640)
  (-0.10200,2.89430)
  (-0.06960,2.93730)
  (-0.03360,2.97347)
  (0.00960,3.00658)
  (0.05640,3.03375)
  (0.11040,3.05704)
  (0.16800,3.07478)
  (0.22920,3.08745)
  (0.29760,3.09566)
  (0.36960,3.09886)
  (0.43080,3.09796)
  (0.49920,3.09366)
  (0.57120,3.08597)
  (0.64680,3.07499)
  (0.80668,3.04440)
  (1.09680,2.97758)
  (1.21560,2.95278)
  (1.33440,2.93399)
  (1.44240,2.92471)
  (1.50720,2.92341)
  (1.57200,2.92545)
  (1.64040,2.93108)
  (1.71240,2.94047)
  (1.85640,2.96730)
  (2.16040,3.03720)
  (2.30121,3.06600)
  (2.44680,3.08817)
  (2.51520,3.09483)
  (2.58000,3.09833)
  (2.65200,3.09842)
  (2.72040,3.09404)
  (2.78520,3.08497)
  (2.84280,3.07193)
  (2.89680,3.05435)
  (2.94720,3.03192)
  (2.99306,3.00480)
  (3.03360,2.97347)
  (3.07346,2.93280)
  (3.10920,2.88277)
  (3.13650,2.82840)
  (3.15588,2.77080)
  (3.16872,2.70600)
  (3.17418,2.63760)
  (3.17241,2.56200)
  (3.16331,2.48280)
  (3.14958,2.41080)
  (3.13035,2.33520)
  (3.10557,2.25600)
  (3.07320,2.16799)
  (3.01560,2.03352)
  (2.87693,1.74840)
  (2.83414,1.64760)
  (2.82015,1.60440)
  (2.81153,1.56840)
  (2.80625,1.53240)
  (2.80470,1.49640)
  (2.80702,1.46040)
  (2.81300,1.42440)
  (2.82331,1.38480)
  (2.83679,1.34520)
  (2.88033,1.24440)
  (3.01200,0.97429)
  (3.06600,0.85005)
  (3.09807,0.76560)
  (3.12295,0.69000)
  (3.14280,0.61800)
  (3.15839,0.54600)
  (3.16951,0.47040)
  (3.17427,0.39840)
  (3.17252,0.33000)
  (3.16471,0.26880)
  (3.15072,0.21120)
  (3.13024,0.15720)
  (3.10271,0.10680)
  (3.06960,0.06270)
  (3.03720,0.02974)
  (2.99829,-0.00120)
  (2.95761,-0.02640)
  (2.91120,-0.04861)
  (2.86080,-0.06671)
  (2.80320,-0.08145)
  (2.74513,-0.09120)
  (2.68080,-0.09715)
  (2.61600,-0.09892)
  (2.54400,-0.09675)
  (2.46840,-0.09057)
  (2.38812,-0.08040)
  (2.30121,-0.06600)
  (2.21021,-0.04800)
  (1.88880,0.02564)
  (1.75920,0.05182)
  (1.69080,0.06269)
  (1.62600,0.07038)
  (1.56120,0.07512)
  (1.50000,0.07661)
  (1.43880,0.07512)
  (1.37400,0.07038)
  (1.30920,0.06269)
  (1.24080,0.05182)
  (1.11120,0.02564)
  (0.78979,-0.04800)
  (0.62160,-0.07895)
  (0.54960,-0.08858)
  (0.47760,-0.09536)
  (0.41280,-0.09853)
  (0.34800,-0.09842)
 };
 \draw[Teal,thick] plot coordinates {
  (1.47120,0.81224)
  (1.53600,0.81263)
  (1.60440,0.82052)
  (1.66920,0.83490)
  (1.73760,0.85699)
  (1.80600,0.88574)
  (1.87800,0.92271)
  (1.95162,0.96720)
  (2.02560,1.01850)
  (2.10228,1.07880)
  (2.17512,1.14360)
  (2.24257,1.21200)
  (2.29743,1.27680)
  (2.34003,1.33800)
  (2.36860,1.39200)
  (2.38601,1.44240)
  (2.39090,1.46760)
  (2.39307,1.49280)
  (2.38977,1.53960)
  (2.37593,1.59000)
  (2.35059,1.64400)
  (2.31615,1.69800)
  (2.26809,1.75920)
  (2.21181,1.82040)
  (2.14386,1.88520)
  (2.07240,1.94559)
  (2.00040,1.99972)
  (1.92840,2.04755)
  (1.85640,2.08908)
  (1.78719,2.12280)
  (1.71960,2.14949)
  (1.65120,2.16975)
  (1.58640,2.18229)
  (1.52160,2.18806)
  (1.45680,2.18690)
  (1.39200,2.17885)
  (1.32720,2.16411)
  (1.25880,2.14166)
  (1.19040,2.11257)
  (1.11840,2.07527)
  (1.04286,2.02920)
  (0.97075,1.97880)
  (0.89343,1.91760)
  (0.82109,1.85280)
  (0.75743,1.78800)
  (0.70257,1.72320)
  (0.65997,1.66200)
  (0.63140,1.60800)
  (0.61399,1.55760)
  (0.60910,1.53240)
  (0.60693,1.50720)
  (0.61023,1.46040)
  (0.62407,1.41000)
  (0.64742,1.35960)
  (0.68130,1.30560)
  (0.72885,1.24440)
  (0.78467,1.18320)
  (0.85214,1.11840)
  (0.92400,1.05728)
  (0.99549,1.00320)
  (1.06800,0.95470)
  (1.14000,0.91285)
  (1.20840,0.87916)
  (1.27680,0.85177)
  (1.34160,0.83205)
  (1.40640,0.81877)
  (1.47120,0.81224)
 };
 \fill[Ink] (0,0) circle (1.500pt);
 \fill[Ink] (0,1) circle (2.598pt);
 \fill[Ink] (0,2) circle (2.598pt);
 \fill[Ink] (0,3) circle (1.500pt);
 \fill[Ink] (1,0) circle (2.598pt);
 \fill[Ink] (1,1) circle (4.500pt);
 \fill[Ink] (1,2) circle (4.500pt);
 \fill[Ink] (1,3) circle (2.598pt);
 \fill[Ink] (2,0) circle (2.598pt);
 \fill[Ink] (2,1) circle (4.500pt);
 \fill[Ink] (2,2) circle (4.500pt);
 \fill[Ink] (2,3) circle (2.598pt);
 \fill[Ink] (3,0) circle (1.500pt);
 \fill[Ink] (3,1) circle (2.598pt);
 \fill[Ink] (3,2) circle (2.598pt);
 \fill[Ink] (3,3) circle (1.500pt);

 \node[anchor=west,align=left,text width=6cm] at (3.85,2.8)
  {$f(t)=t(t-1)(t-2)(t-3)$\\[5pt]
   $f(x)+\sqrt2\,f(y)=0$};
 \node[anchor=west,align=left,text width=6cm] at (3.85,1.65)
  {Two independent $\mathrm{Bin}(3,\tfrac12)$ coordinates\\[5pt]
   $h(z)=\bigl[(1+e^{z_1})(1+e^{z_2})/4\bigr]^3$};
 \node[anchor=west,align=left,text width=6cm] at (3.85,.48)
  {Six nonpoint factors: $d(k-1)=6$.\\[5pt]
   All powers: $\Lambda=\tfrac13\N$.};
\end{tikzpicture}
\caption{Both sharp bounds in dimension two and degree four.
The smooth quartic contains the complete $4\times4$ binomial support;
marker areas are proportional to its probability masses.
The critical values of $f$ are $-1$ and $9/16$, so zero is a regular
value of this polynomial.
The six Bernoulli factors and the denominator three attain
Theorems~\ref{thm:factors} and~\ref{thm:powers} simultaneously.}
\label{fig:sharp}
\end{figure}

\begin{example}[A missing smaller root, following Dugu\'e]
\label{ex:dugue}
The numerical semigroup in Theorem~\ref{thm:powers} can have a gap.
Consider the classical polynomial from \cite[p.~45]{Dugue},
\[
 g(z)=1+2z-z^2+3z^3+3z^4,\qquad g(1)=8.
\]
The coefficients of $g^2$ and $g^3$, in increasing order, are respectively
\begin{align*}
 &(1,4,2,2,19,6,3,18,9),\\
 &(1,6,9,5,36,60,8,81,117,27,54,81,27).
\end{align*}
They are positive. Every integer $j\ge2$ is a nonnegative integer
combination of $2$ and $3$, so $(g/8)^j$ is a probability generating
function for every $j\ge2$, whereas $g/8$ is not.

Let $\mu$ have probability generating function $(g/8)^2$.
The polynomial $g$ has simple nonzero complex roots
($\gcd(g,g')=1$). Hence $h(s)=[g(e^s)/8]^2$ has zeros of order two.
Lemma~\ref{lem:compactpower} and the logarithmic derivative identity
force $2t\in\N$ for every admissible local power. The preceding
coefficient calculation then gives
\[
 \Lambda_{\mathrm{loc}}(\mu)=\{j/2:j=2,3,4,\ldots\}.
\]
Thus $q=2$ and $S=\{0,2,3,4,\ldots\}$, while the identical square
root does not exist. This example is included to distinguish the
denominator of the power semigroup from an attained smallest root.
\end{example}

\begin{remark}[Why the leading-form assumption is used]
Ellipticity supplies the two real-direction contradictions in the proofs:
$p_k(w)\ne0$ after the Tverberg construction, and $p_k(b)\ne0$ at the
normal of the nearest complex zero. A degree bound alone cannot control
the factors of laws in a proper affine subspace. For example the
polynomial $p(x)=x_d^k$ vanishes on a hyperplane, which supports binomial
laws of arbitrarily large order and nonpoint infinitely divisible laws.
Even a smooth cylindrical support equation can admit a compact law
with infinitely many nonpoint factors: take a sphere law in the first
coordinates and, independently, a uniform variable on an interval in the
last coordinate. The latter is the sum of independent binary digits.
\end{remark}

\begin{remark}[Finite support in convex position]
There is another setting in which a simple zero can be detected without
an elliptic equation. If a finite nonpoint support is in convex position,
choose an edge of its convex hull. An exposing tilt converges to a
two-point law on the endpoints, and its transform has simple zeros.
Rouch\'e's theorem transfers one of them to the original transform.
The local power set is therefore exactly $\N$ by
Lemma~\ref{lem:compactpower}. The spherical theorem covers arbitrary
angular laws, including continuous and singular laws, for which this
finite-edge argument is unavailable.
\end{remark}

\end{document}